\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,headheight=15pt]{geometry}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,graphicx,fancyhdr}
\usepackage[hidelinks]{hyperref}
\begin{document}
\begin{center}
{\LARGE\bfseries Sharp anisotropic Hurwitz inequalities\par}
\medskip
{\large Extremal curves and stability near parallelograms\par}
\medskip
{\small 27 December 2026}
\end{center}
\textbf{Abstract.} For a smooth Minkowski plane with positively curved isoperimetrix $I$, we determine the least coefficient multiplying the absolute signed area of the Minkowski evolute in a reverse isoperimetric inequality. It is $\frac{4A(I)}{\lambda}$, where $\lambda$ is the first positive even eigenvalue of the centro-affine Laplacian of $I$. We classify equality without imposing symmetry on the input curve. After division by $A(I)$ the sharp coefficient lies in $[1,2)$. Ellipses attain 1, and smooth approximations of a square approach 2. Its distance from 2 is bounded above and below, to linear order, by the multiplicative Banach--Mazur distance of $I$ from parallelograms minus one. We construct the approximating parallelogram from a maximum and a minimum of an eigenfunction for $\lambda$.

\section{The geometric question}

Let $I$ be an origin-symmetric convex body in $\mathbb{R}^{2}$ with smooth boundary of positive Euclidean curvature. Its support function in the outward normal direction $u(\theta) = \left( \cos\theta,\sin\theta \right)$ is $H(\theta)$. Thus $H > 0$, $H(\theta + \pi) = H(\theta)$ and $B = H + H'' > 0$. We work with smooth, positively oriented closed convex ovals $\Gamma$ of positive curvature. The associated anisotropic length is $L_{H} = \int_{\Gamma}Hds$, where $s$ is Euclidean arclength and $H$ is evaluated at the outward normal. Define
\[\Delta_{H}(\Gamma) = L_{H}^{2} - 4A(I)A(\Gamma).\]
Write $e$ for the anisotropic evolute, the locus of the centres of the osculating translates and dilates of $I$. Its area is algebraic, with multiplicities. We seek the least dimensionless $\mathcal{C}(I)$ such that for every such oval,
\[\Delta_{H}(\Gamma) \leq \mathcal{C}(I)A(I)\left| {A(e)} \right|.\tag{1}\]
For the unit disk this is Hurwitz's inequality with $\mathcal{C} = 1$ [1]. Kwong, Parkins and Wheeler [2, Theorem 1 and p. 3] obtained the bound $\mathcal{C} \leq 4$ and asked for the sharp constant. We answer their question in the positive-curvature setting used in their formulas. In their notation, the tangent angle is $\theta + \frac{\pi}{2}$, the inward Minkowski normal is $- (Hu + H'u')$, and $H(\theta) = h\left( \theta + \frac{\pi}{2} \right)$. This change of angle is essential when the norm is anisotropic.

Throughout, smooth means $C^{\infty}$. Positive curvature is an explicit hypothesis on both boundaries. Strict convexity by itself need not imply it. The limiting parallelograms in this paper are comparison bodies.

\subsection*{Two different stability questions}
For a fixed norm, \S{}4 gives a sharp remainder measuring the distance of the curvature radius from equality modes. Allowing the norm to vary leads to a different question. Sections 5--7 show how a coefficient close to the uniform supremum determines the shape of the isoperimetrix, up to an invertible linear map.

\clearpage
\section{Sharp constants and equality}

Put $w = HB$. The operator and spectral number used below are
\[\mathcal{D}f = - \frac{\left( H^{2}f' \right)'}{w},\quad\lambda = \min_{f \neq 0,\int wf = 0}\frac{\int H^{2}(f')^{2}}{\int wf^{2}}.\tag{2}\]
In this minimum take $\pi$-periodic Sobolev functions of class $H^{1}$. Evenness here means invariance under the antipodal map. Integrals without limits use $d\theta$ on $\lbrack 0,2\pi\rbrack$, unless otherwise specified.

\par\medskip\noindent\textbf{Theorem A  (fixed plane).}\enspace
The optimal coefficient in (1) is $\mathcal{C}(I) = \frac{4}{\lambda}$. Write $p$ for the Euclidean support function of $\Gamma$. Equality holds precisely for
\[p(\theta) = aH(\theta) + v \cdot u(\theta) + H(\theta)z(\theta),\]
where $v \in \mathbb{R}^{2}$, $a > 0$, $\mathcal{D}z = \lambda z$, $z$ is $\pi$-periodic and $a + (1 - \lambda)z > 0$ everywhere. The zero function is allowed. Nontrivial equality curves exist for every $I$.
\par\smallskip

Write $d = d(I) = \inf\left\{ t \geq 1:P \subseteq I \subseteq tP \right\}$, where $P$ ranges over nondegenerate centred parallelograms. This is the multiplicative Banach--Mazur distance to the square.

\par\medskip\noindent\textbf{Theorem B  (varying the plane).}\enspace
We have $1 \leq \mathcal{C}(I) < 2$, with $\mathcal{C}(I) = 1$ precisely for ellipses. Moreover,
\[\frac{d - 1}{2d} \leq 2 - \mathcal{C}(I) \leq 10(d - 1).\tag{3}\]
Consequently the best uniform coefficient is 2. A sequence approaches 2 exactly when its distance $d$ tends to 1. The constants in (3) are explicit, with no claim of numerical optimality.
\par\smallskip

\begin{center}
\includegraphics[width=.95\linewidth]{examples.pdf}\\
\makebox[.31\linewidth]{Disk}\makebox[.31\linewidth]{Fourfold perturbation}\makebox[.31\linewidth]{Rounded square}
\end{center}
\begingroup\small
\textbf{Figure 1.} The dashed outline is $I$, the teal oval approximates a nontrivial equality case, and the copper front is its evolute. Each panel uses a common scale for its three curves. The parameters and numerical construction appear in \S{}8.
\endgroup

\subsection*{Relation to earlier spectral bounds}
The qualitative lower bound $\lambda \geq 2$ in (2) is the planar local logarithmic Brunn--Minkowski inequality in spectral form, consistent with [5, Theorem 1.4]. Milman [6] gives the other endpoint. Our focus is the exact conversion to the evolute problem and the two quantitative directions in (3).

\clearpage
\section{The geometric quadratic forms}

For any smooth closed parametrized curve $X$ we use
\[A(X) = \frac{1}{2}\int\det(X,X')d\theta.\]
The normal-angle parametrizations of the oval and the isoperimetrix are
\[X = pu + p'u',\quad Y = Hu + H'u',\quad X' = (p + p'')u',\quad Y' = Bu'.\]
The osculating scale at $\theta$ is $\rho = \frac{p + p''}{B} > 0$, so $e = X - \rho Y$ and $e' = - \rho'Y$. In particular this definition also treats the cusps of $e$. Expanding the signed area and integrating the cross terms by parts gives
\[2A(e) = 2A(\Gamma) - 2\int\rho\det(Y,X') + \int\rho^{2}\det(Y,Y') = 2A(\Gamma) - \int\rho^{2}w.\]
This is the specialization of the normal graph identity in [2, Lemma 6].

Set $f = \frac{p}{H}$ and use the inner product $\langle f,g\rangle = \int fgw$. Direct differentiation gives
\[\rho = \left( 1 - \mathcal{D} \right)f,\quad 2A(\Gamma) = \langle f,\left( 1 - \mathcal{D} \right)f\rangle,\]
\[L_{H} = \int w\rho = \int wf,\quad 2A(I) = \int w.\tag{4}\]
Indeed, expanding $(Hf)''+Hf=Bf+2H'f'+Hf''$ gives the radius formula. The length identity then follows from $\int w\mathcal D f=0$ by periodicity.

\subsection*{Spectral background}
The double-evolute operator, its periodic eigenfunctions and the decomposition by half-turn symmetry were studied by Craizer, Teixeira and Balestro [3]. Related expansions of signed area occur in Segadas dos Santos [4]. We give the ordering argument needed here to cover ovals without central symmetry.

On the whole circle $\mathcal{D}$ is nonnegative and self-adjoint in $L^{2}(wd\theta)$ with periodic $H^{2}$ domain. Its energy is $\int H^{2}(f')^{2}$. Smooth positive coefficients on a compact circle give a compact resolvent and a complete smooth eigenbasis. For instance, the resolvent at $- 1$ maps $L^{2}$ boundedly into $H^{1}$ by the energy estimate, and the embedding into $L^{2}$ is compact. Translation by $\pi$ commutes with $\mathcal{D}$, so the basis can be taken periodic or antiperiodic over a half-turn.

The zero eigenspace consists of constants. The equation $\mathcal{D}f = f$ is equivalent to $(Hf)'' + Hf = 0$. Its two solutions up to linear combinations are $\frac{\cos\theta}{H}$ and $\frac{\sin\theta}{H}$, corresponding to translation of the oval.

\subsection*{The disk as a normalization check}
For $H = 1$ we have $\mathcal{D}f = - f''$ and $\lambda = 4$. The predicted coefficient of $\left| {A(e)} \right|$ is $\pi$. The support functions in Theorem A become
\[p = a + v \cdot u + b\cos(2\theta) + c\sin(2\theta),\quad a > 3\sqrt{b^{2} + c^{2}}.\]
Indeed $p + p''$ has minimum $a - 3\sqrt{b^{2} + c^{2}}$. The first harmonic moves the oval without changing its curvature radius. The second harmonic accounts for all noncircular equality cases.

\clearpage
\section{Proof of Theorem A}

\subsection*{The first mode after translations}
Write $\alpha_{j}$ for the eigenvalues in the $\pi$-periodic sector and $\beta_{j}$ for the antiperiodic sector, indexed from 1 with multiplicities. Thus $\alpha_{1} = 0$ and $\alpha_{2} = \lambda$. Put $y = Hf$. Integration on $\lbrack 0,\pi\rbrack$ gives, for either boundary condition,
\[\int_{0}^{\pi}\left( H^{2}(f')^{2} - wf^{2} \right)d\theta = \int_{0}^{\pi}\left( (y')^{2} - y^{2} \right)d\theta.\]
The boundary term vanishes because $f^{2}$ is periodic. For antiperiodic $y$, extend to the full circle. Its mean vanishes, so Wirtinger's inequality makes the right side nonnegative, with equality exactly for first harmonics. Thus $\beta_{1} = \beta_{2} = 1$.

Let $\eta_{j}$ be the Dirichlet eigenvalues on $\lbrack 0,\pi\rbrack$ with the same weights. In either half-turn form domain the endpoint values are linked by a sign. Imposing $f(0)=0$ therefore gives the Dirichlet domain by a single independent constraint. By the min--max principle, $\alpha_{j} \leq \eta_{j} \leq \alpha_{j + 1}$ and $\beta_{j} \leq \eta_{j} \leq \beta_{j + 1}$. In particular,
\[1 = \beta_{2} \leq \eta_{2} \leq \beta_{3},\quad\alpha_{2} \leq \eta_{2},\quad\alpha_{2} \geq \eta_{1} \geq \beta_{1} = 1.\]
No eigenvalue belongs to both sectors. The transfer matrix over a half-turn for $\left( f,H^{2}f' \right)$ has determinant 1, since its system has trace zero. Shared eigenvalues would give multipliers $+ 1, - 1$. Thus $1 < \lambda < \beta_{3}$. This proves the required ordering on the full circle.

\subsection*{Diagonalization and admissibility}
Let $c_{j}$ be the coefficients of $f$ in a real orthonormal eigenbasis for the full circle, with eigenvalues $\nu_{j}$. Using (4) and subtracting the constant mode gives
\[\frac{\Delta_{H}(\Gamma)}{2A(I)} = \sum_{\nu_{j} > 1}\left( \nu_{j} - 1 \right)c_{j}^{2},\quad - 2A(e) = \sum_{\nu_{j} > 1}\nu_{j}\left( \nu_{j} - 1 \right)c_{j}^{2}.\tag{5}\]
The series converge since $f$ is smooth. The signed evolute area is nonpositive. Comparing term by term proves (1) with $\frac{4}{\lambda}$ and restricts equality to modes $0,1,\lambda$. Written in support functions this is the formula in Theorem A, with $a = \frac{L_{H}}{2A(I)}$. The condition $\rho = a + (1 - \lambda)z > 0$ is exactly $p + p'' > 0$. It suffices for a smooth strictly convex oval by the support parametrization. Any nonzero $\lambda$-eigenfunction, scaled down with $a = 1$, produces such an oval with $A(e) < 0$. This proves sharpness. \hfill$\square$

\subsection*{A sharp remainder for the fixed plane}
Let $\mu$ be the next distinct eigenvalue after $\lambda$, and let $r$ be the orthogonal projection of $f$ onto modes strictly above $\lambda$. Formula (5) also gives
\[\left| {A(e)} \right| - \frac{\lambda}{4A(I)}\Delta_{H}(\Gamma) \geq \frac{\mu - \lambda}{2(\mu - 1)}\int w\left( \left( \mathcal{D} - 1 \right)r \right)^{2}.\]
Indeed $\frac{\nu - \lambda}{\nu - 1}\geq\frac{(\mu - \lambda)}{\mu - 1}$ for $\nu \geq \mu$. The optimal coefficient here is $\frac{\mu - \lambda}{2(\mu - 1)}$, with equality exactly when the only modes present have eigenvalues in $\left\{ 0,1,\lambda,\mu \right\}$. A small nonzero perturbation of a constant in the $\mu$-eigenspace proves optimality.

\clearpage
\section{A positive inverse and a parallelogram}

In the rest of the proof, $\lambda$ is as in (2). For $\pi$-periodic $g$ we have the inverse formula
\[Kg(x) = \left( 1 - \mathcal{D} \right)^{- 1}g(x) = \int_{0}^{\pi}k(x,y)g(y)dy,\quad k(x,y) = \frac{\left| {\sin(x - y)} \right|B(y)}{2H(x)}.\tag{6}\]
Indeed $v = HKg$ solves $v'' + v = Bg$. The Green function on the circle of length $\pi$ is $\frac{\left| {\sin x} \right|}{2}$, with derivative jump one and no periodic homogeneous solution. In particular $K1 = 1$ and each row is a probability density. The absolute sine representation is also a planar generating-measure formula for symmetric convex bodies, related to the zonoid method of [5].

Take a real $\lambda$-eigenfunction $z$ and choose a maximum at $a$ and a minimum at $b$, distinct modulo $\pi$. Put
\[\delta = \int_{0}^{\pi}\min(k(a,y),k(b,y))dy,\quad\tau = \frac{1}{\lambda - 1}.\]
The overlap is positive. Since $Kz = - \tau z$, subtracting the common part of the two rows gives
\[\tau\left( z(a) - z(b) \right) = Kz(b) - Kz(a) \leq (1 - \delta)\left( z(a) - z(b) \right).\]
Consequently $\lambda > 2$ and
\[0 < \delta \leq 1 - \tau = \frac{\lambda - 2}{\lambda - 1} \leq 2 - \frac{4}{\lambda}.\tag{7}\]
\subsection*{Reconstructing a comparison body}
Let $u(x) = ru(a) + su(b)$ and set $X = |r|H(a)$, $Y = |s|H(b)$. The sum $X + Y$ is the support function of the centred parallelogram
\[Q = \left\{ v \in \mathbb{R}^{2}:\left| {v \cdot u(a)} \right| \leq H(a),\left| {v \cdot u(b)} \right| \leq H(b) \right\}.\]
Taking determinants against $u(y)$ gives the same linear decomposition of $\sin(x - y)$. Use (6) on 1. The triangle inequality gives $H(x) \leq X + Y$. For real $p,q$, the triangle deficit $|p|+|q|-|p+q|$ is bounded by $2\min(|p|,|q|)$. Hence
\[X + Y - H(x) \leq 2\int_{0}^{\pi}\min(Xk(a,y),Yk(b,y))dy \leq 2\delta(X + Y).\]
If $\delta < \frac{1}{2}$, this yields $(1 - 2\delta)Q \subseteq I \subseteq Q$, so $\frac{d - 1}{2d} \leq \delta$. If $\delta \geq \frac{1}{2}$, the same scalar inequality is immediate. Together with (7) this proves the left inequality in (3) and the strict upper bound $\mathcal{C}(I) < 2$.

\subsection*{A certificate from a single oval}
One need not compute the spectrum to infer proximity to a parallelogram. If $A(e) \neq 0$ and $\Delta_{H}(\Gamma) \geq (2 - \sigma)A(I)\left| {A(e)} \right|$ for some $0 < \sigma < \frac{1}{2}$, then $\delta \leq \sigma$ by (7). With the two supporting directions above one has
\[(1 - 2\sigma)Q \subseteq I \subseteq Q,\quad d(I) \leq \frac{1}{1 - 2\sigma}.\]
This follows from a single high area ratio. There is no requirement that the oval itself realize the optimum.

\clearpage
\section{From containment to the spectral estimate}

The number $\lambda$ is invariant under invertible linear maps. Indeed, for a matrix $F$ write $F^{\top}u(\theta) = r(\theta)u\left( \psi(\theta) \right)$. Then
\[H_{FI} = rH(\psi),\quad\psi' = \frac{\det F}{r^{2}},\quad B_{FI} = \frac{\left( \det F \right)^{2}}{r^{3}}B(\psi).\]
The last identity follows by differentiating twice, using $r'' + r = {r(\psi')}^{2}$ and $\left( r^{2}\psi' \right)' = 0$. Replacing a test $f$ by $f \circ \psi$ multiplies both the energy and weighted mass by $\left| {\det F} \right|$, preserving the zero mean condition and half-turn symmetry.

Suppose $P \subseteq I \subseteq tP$ and transform $P$ to the square $\lbrack - 1,1\rbrack^{2}$. With $c = \left| {\cos\theta} \right|$, $s = \left| {\sin\theta} \right|$, $h = c + s$ and $\varepsilon = t - 1$, we have $h \leq H \leq th$. Test (2) by the Lipschitz function $g = \frac{c - s}{h}$ after subtracting its $w$-mean. Almost everywhere $\left| {g'} \right| = \frac{2}{h^{2}}$. Since $\int\frac{1}{h^{2}} = 4$ by the substitution $x = \tan\theta$ on a quadrant,
\[\int H^{2}(g')^{2} \leq 16t^{2}.\tag{8}\]
For the mass we can replace $H$ by $h$ before minimizing over constants. All integrals here are over a full turn. Distributional integration by parts gives
\[\int cB = 4H\left( \frac{\pi}{2} \right),\quad\int sB = 4H(0),\quad\int\max(c,s)B \geq 8.\]
For the last assertion use $\max(c,s) = \frac{\left| {\cos\theta + \sin\theta} \right| + \left| {\cos\theta - \sin\theta} \right|}{2}$. Its second derivative plus itself is a nonnegative measure on the four diagonals, with mass $\sqrt{2}$ at each, where $H \geq \sqrt{2}$. Thus $8 \leq \int hB \leq 8t$, $\int\min(c,s)B \leq 8\varepsilon$ and $\left| {\int hBg} \right| \leq 4\varepsilon$. Since $hg^{2} = h - \frac{4cs}{h} \geq \max(c,s) - 3\min(c,s)$,
\[\min_{a}\int w(g-a)^2 \geq \int hBg^{2} - \frac{(\int hBg)^{2}}{\int hB} \geq 8 - 24\varepsilon - 2\varepsilon^{2}.\]
By (8), $\frac{1}{\lambda} \geq \frac{8 - 24\varepsilon - 2\varepsilon^{2}}{16t^{2}}$, valid even when the numerator is negative. In particular
\[2 - \frac{4}{\lambda} \leq \frac{10\varepsilon + \frac{5\varepsilon^{2}}{2}}{(1 + \varepsilon)^{2}} \leq 10\varepsilon.\]
Taking the infimum over admissible $t$ proves the other half of (3).

\subsection*{Why this test function is effective}
The profile $g$ takes the values $+ 1$ and $- 1$ at the two pairs of axial normals. For the exact square, all of its curvature measure lies on those normals. The function is continuous and interpolates across each quadrant with $h^{2}g'$ constant there. On bodies sandwiched between close squares, the diagonal test above controls the loss of weighted variance even when the curvature densities are far from uniformly close.

\clearpage
\section{Ellipses and the sharp uniform coefficient}

The remaining estimate $\lambda \leq 4$ with equality only for ellipses is the planar case of Milman's centro-affine isospectral inequality [6, Theorem 1.1]. We include the planar fourth-moment argument to make the normalization transparent.

Write $\mathbb{E}$ for integration against the probability measure $\frac{wd\theta}{\int w}$. Choose an invertible matrix $F$ so that $Z = \frac{Fu}{H}$ has $\mathbb{E}\left\lbrack ZZ^{\top} \right\rbrack = \text{Id}$, possible since every nonzero linear projection has positive second moment. For any unit vector $v$, the function $l = v \cdot Z$ satisfies $\mathcal{D}l = l$ and $\mathbb{E}\left\lbrack l^{2} \right\rbrack = 1$. Multiply by $l^{3}$ and integrate by parts. This gives
\[\int H^{2}\left( \left( l^{2} \right)' \right)^{2} = 4\int H^{2}l^{2}(l')^{2} = \frac{4}{3}\int wl^{4}.\]
Testing (2) with $l^{2} - 1$, which is $\pi$-periodic, yields
\[\lambda\left( \mathbb{E}\left\lbrack l^{4} \right\rbrack - 1 \right) \leq \frac{4}{3}\mathbb{E}\left\lbrack l^{4} \right\rbrack.\]
Averaging the fourth moment over unit $v$ gives $\frac{3}{8}\mathbb{E}\left\lbrack |Z|^{4} \right\rbrack \geq \frac{3}{2}$, since $\mathbb{E}\left\lbrack |Z|^{2} \right\rbrack = 2$. Some direction thus gives $\lambda \leq 4$. If $\lambda = 4$, all fourth moments are at most $\frac{3}{2}$, forcing equality in the averaged inequality. Hence $|Z|^{2} = 2$ identically and $H = \frac{\left| {Fu} \right|}{\sqrt{2}}$ is an ellipse support function. Conversely the disk has $\lambda = 4$ by Fourier series and \S{}6 gives the ellipse case.

\subsection*{Approaching the opposite endpoint}
For $0 < \varepsilon \leq 1$ take the Minkowski sum of two ellipses with support function
\[H_{\varepsilon}(\theta) = \sqrt{\cos^{2}\theta + \varepsilon^{2}\sin^{2}\theta} + \sqrt{\sin^{2}\theta + \varepsilon^{2}\cos^{2}\theta}.\]
Each summand $q$ satisfies $q + q'' = \frac{\varepsilon^{2}}{q^{3}} > 0$, and
\[h \leq H_{\varepsilon} \leq (1 + \varepsilon)h,\quad h = \left| {\cos\theta} \right| + \left| {\sin\theta} \right|.\]
Thus $d \leq 1 + \varepsilon$ and \S{}6 gives $\mathcal{C}(I_{\varepsilon}) \geq 2 - 10\varepsilon$. Theorem A produces actual smooth equality ovals for each $\varepsilon$, so no smaller uniform coefficient works. Equation (7) rules out attainment of 2 in the smooth class. In particular, (3) gives both implications in the sequential characterization of near-maximizers.

In fact every value in $\lbrack 1,2)$ occurs. At $\varepsilon = 1$ the body is a disk. For $\varepsilon > 0$ the two positive weights $H_{\varepsilon}^{2}$ and $H_{\varepsilon}B_{\varepsilon}$ vary continuously in the uniform norm. Locally each is bounded between factors $1 \pm o(1)$ times its value at the base parameter. These comparisons pass to the energy and to the minimum over constants in the variance. Thus (2) varies continuously and the intermediate value theorem applies. \hfill$\square$

\clearpage
\section{Independent numerical checks}

We used a real Fourier basis with frequencies $0,2,\ldots,192$ in (2) and 2,048 equally spaced nodes on a half-turn. A separate computation discretized (6) on 512 nodes and took $1 - \frac{1}{\xi}$ for the most negative eigenvalue $\xi$ of the symmetric conjugate matrix. The last column evaluates $\frac{\Delta_{H}}{A(I)\left| {A(e)} \right|}$ using polygonal areas and edge lengths, independently of (5).

\begin{center}\small\renewcommand{\arraystretch}{1.24}\begin{tabular}{lrrrr}\hline
\textbf{Body} & \textbf{Ritz} $\lambda$ & \textbf{Kernel} $\lambda$ & $\frac{4}{\lambda}$ & \textbf{Area ratio}\\
\hline
Disk & 4.000000 & 3.999972 & 1.000000 & 1.000000\\
Ellipse, axes 1.7, 1 & 4.000000 & 3.999956 & 1.000000 & 1.000000\\
Fourfold & 3.095617 & 3.095596 & 1.292149 & 1.292149\\
$\varepsilon = 0.25$ & 2.758109 & 2.758086 & 1.450269 & 1.450269\\
$\varepsilon = 0.12$ & 2.359592 & 2.359563 & 1.695209 & 1.695209\\
$\varepsilon = 0.06$ & 2.179646 & 2.179603 & 1.835160 & 1.835161\\
\hline\end{tabular}\end{center}
The fourfold body has $H = 1 + 0.05\cos(4\theta)$. The last three bodies are those of \S{}7. Figure 1 shows the disk, the fourfold example and $\varepsilon = 0.12$. For an approximate eigenfunction $z$ we use $p = H(1 + bz)$ with $b$ chosen so that $(\lambda - 1)\max\left| {bz} \right| = 0.76$. We differentiate the Fourier series to form $\rho$ and sample 32,768 points on a full turn. The computations are diagnostics, with no role in the proofs.

\subsection*{Provenance and verification}
OpenAI Codex generated the research arguments, exposition, and numerical checks. The calculations are consistency tests, not formal proofs. This version has not undergone independent human peer review.
\subsection*{References}\small

[1] J. Cufí, E. Gallego and A. Reventós. \href{https://arxiv.org/abs/1704.00944}{A note on Hurwitz's inequality}. arXiv:1704.00944.

[2] K.-K. Kwong, S. Parkins and G. Wheeler. \href{https://arxiv.org/abs/2603.23946v2}{Heintze--Karcher and reverse Alexandrov--Fenchel inequalities via focal geometry}. arXiv:2603.23946v2 (2026), pp. 3, 6--9.

[3] M. Craizer, R. Teixeira and V. Balestro. \href{https://arxiv.org/abs/1608.01651}{Closed cycloids in a normed plane}. arXiv:1608.01651, \S{}\S{}2--5.

[4] R. Segadas dos Santos. \href{https://www.maxwell.vrac.puc-rio.br/47853/47853.PDF#page=42}{Cáusticas de Wigner e conjuntos de medida de largura constante em planos normados com bolas unitárias suaves ou poligonais}. PhD thesis, PUC-Rio (2019), pp. 42--44.

[5] R. van Handel. \href{https://web.math.princeton.edu/~rvan/logzon221121.pdf}{The local logarithmic Brunn--Minkowski inequality for zonoids}. See especially \S{}\S{}2.1 and 3.2.

[6] E. Milman. \href{https://arxiv.org/abs/2103.02994}{A sharp centro-affine isospectral inequality of Szegö--Weinberger type and the $L^{p}$-Minkowski problem}. arXiv:2103.02994, Theorems 1.1--1.2.

\end{document}